\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Deleting integers to avoid perfect-power products},
  pdfauthor={Baris Ari - BarisLabs},
  pdfsubject={Problem 34 of Fleiner, Juhasz, Kover, Pach and Sandor}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Ent}{\mathcal H}
\newcommand{\Ddis}{D_{\mathrm{dist}}}
\newcommand{\Drep}{D_{\mathrm{rep}}}

\title{Deleting integers to avoid perfect-power products\\
       \large A classification for fewer factors than the exponent}
\author{Baris Ari \(\cdot\) BarisLabs\\
        \small Independent research direction and curation}
\date{}

\begin{document}
\maketitle

\begin{abstract}
For fixed integers \(1<k<d\), how many integers must we delete from
\(\{1,\ldots,n\}\) so that no product of \(k\) remaining entries is a
perfect \(d\)th power? Problem~34 of Fleiner, Juh\'asz, K\"ov\'er, Pach
and S\'andor asks whether this minimum has order \(n^{k/d}\) under both
the distinct and repeated factor conventions. The order holds precisely
when \((k,d)=(2,3)\). In all other cases both deletion counts divided by
\(n^{k/d}\) tend to zero or both tend to infinity. A finite-support entropy
threshold determines which limit occurs. For the upper bound we construct
a set meeting every forbidden tuple. For the lower bound we find a matching of
forbidden tuples by controlling collisions between prime assignments.
\end{abstract}

\section{Statement}

Write \(\Ddis(k,d;n)\) and \(\Drep(k,d;n)\) for the minimum number of
deletions from \([n]=\{1,\ldots,n\}\) so that the product of \(k\) remaining
entries is never a perfect \(d\)th power. In the first minimum the entries
must be distinct. In the second, the entries may repeat. With \(k<d\),
a tuple cannot be partitioned into groups of \(d\) identical entries, so
the exception in the repeated-factor convention of \cite{FJKPS} is vacuous.
Taking complements gives
\[
 \Ddis(k,d;n)=n-F_{k,d}(n)\le n-f_{k,d}(n)=\Drep(k,d;n)
\]
in the notation of that paper. For example, \(2\cdot4=2^3\) forces either
2 or 4 to be deleted in both cube-pair problems once \(n\ge4\).
The tuple \(4\cdot4=2^4\) forces deletion of 4 in the repeated fourth-power
problem.

\begin{theorem}\label{thm:main}
For fixed integers \(1<k<d\) put \(q=d-k\) and
\[
 A(k,q)=\min_{0<y\le1} y^{-q/k}\sum_{j=0}^{q}y^j .
\]
The minimum is attained. For either deletion count \(D\),
\[
 \lim_{n\to\infty}\frac{D(k,d;n)}{n^{k/d}}
 =
 \begin{cases}
  0 & A(k,q)<2,\\[2pt]
  \displaystyle\frac{3}{2}
  \left(\sum_{t=1}^{\infty}t^{-2}\right)
  \prod_{p\ \mathrm{prime}}(1-3p^{-2}+2p^{-3})
       & A(k,q)=2,\\[5pt]
  +\infty & A(k,q)>2 .
 \end{cases}
\]
Equality \(A(k,q)=2\) holds exactly when \((k,d)=(2,3)\).
In particular the simultaneous bounds
\[
 n^{k/d}\ll \Ddis(k,d;n)\le\Drep(k,d;n)\ll n^{k/d}
\]
hold precisely for \((k,d)=(2,3)\), and the same characterisation holds
for the two-sided order estimate for either minimum separately.
\end{theorem}

Taking \(q=1\) gives a zero limit for every \(k\ge3\).
For \(k=7\), testing \(y=1/4\) shows \(A(7,2)<2\), since
\((21/16)^7<2^7/16\). The case \(A(7,3)>2\) follows from the bound
for \(k\le3q\) in Section~\ref{sec:threshold}. Thus the two limits for
seven factors are already different at the ninth and tenth powers.

Fleiner et al.\ \cite{FJKPS} proved the order \(n^{2/3}\) for cube pairs.
Quan-Hui Yang and Lilu Zhao \cite{YZ} obtained the leading constant
and, for all \(d\ge3\), a common asymptotic equivalent
\(C_d n^{2/d}(\log n)^{d-3}\) with \(C_d>0\) and refuted the general
estimate for \(k=2,d\ge4\). Their result has a prior Lean formalisation by
Google DeepMind \cite{DM}. Section~\ref{sec:pairs} supplies the pair
limits needed here directly.

For distinct factors, Chae, Yip and Yoo \cite{CYY} study \(d\mid k\),
including \(k=d\). Pach and S\'andor \cite{PS} study sets avoiding
perfect \(d\)th powers as products of any nonempty subset.
A previous BarisLabs release
contains the zero-limit result on \(d=k+1\) for \(k\ge3\) \cite{BL1}.
The sharper diagonal estimates recorded with that work involve a
logarithmic rate function also found in Ford's two-dimensional and
Koukoulopoulos's higher-dimensional multiplication-table estimates
\cite{Ford,Kouk}.

For \(k\ge3\) the threshold arises from primes that occur in every factor. When
such a prime appears to its first power in the \(d\)th root of the
product, its exponents in the \(k\) factors are \(1+t_1,\ldots,1+t_k\)
with \(\sum_i t_i=q\). Below the threshold, weights indexed by the
\(t_i\) have product one across the tuple and give a small set of
integers that meet all forbidden tuples. Above the threshold, a symmetric
law on the same exponent patterns yields enough pairwise disjoint
forbidden tuples to force both deletion counts to grow faster than \(n^{k/d}\).

\section{Prime estimates}\label{sec:primes}

All logarithms are natural. Constants in estimates may depend on fixed
parameters but are independent of the cutoff \(n\). We use the following
elementary prime estimates:
\begin{equation}\label{eq:primes}
 \vartheta(x)=\sum_{p\le x}\log p\asymp x,\qquad
 \sum_{p\le x}\frac1p=\log\log x+O(1).
\end{equation}
For completeness, primes in \((m,2m]\) divide \(\binom{2m}{m}\).
At \(m=2^j\), summing the bounds \(\log\binom{2m}{m}\le2m\log 2\)
gives the upper bound for \(\vartheta\) at powers of two and hence for all
\(x\). Set \(\psi(x)=\sum_{p^a\le x}\log p\).
In the valuation of \(\binom{2m}{m}\) each \(p^a\) contributes
\(\lfloor 2m/p^a\rfloor-2\lfloor m/p^a\rfloor\in\{0,1\}\).
Thus \(\psi(2m)\ge\log\binom{2m}{m}\ge 2m\log 2-\log(2m+1)\).
The upper bound for \(\vartheta\) gives
\(\psi(x)-\vartheta(x)=O(\sqrt{x}\log x)\), proving the lower bound for
\(\vartheta\) and the upper bound \(\psi(x)\ll x\).
Now
\[
 \sum_{m\le x}\log m=\sum_{p^a\le x}\log p\,\lfloor x/p^a\rfloor
   =x\sum_{p\le x}\frac{\log p}{p}+O(x).
\]
The error follows from the bound for \(\psi\) and convergence of
\(\sum_p\sum_{a\ge2}(\log p)/p^a\). Integral comparison on the
left gives \(x\log x+O(x)\). Partial summation gives the second estimate
in \eqref{eq:primes}. In particular \(\pi(x)\ll x/\log x\), by separating
primes below \(\sqrt{x}\). There is a fixed \(B>1\) for which
\([Q/B,Q]\) contains \(\gg Q/\log Q\) primes for all sufficiently large
\(Q\), by taking \(B\) large enough that
\(\vartheta(Q/B)\) is at most half the lower bound for \(\vartheta(Q)\).

\begin{lemma}\label{lem:moment}
For fixed \(z>0\), let \(g_z(m)=z^{\omega(m)}\) when \(m\) is squarefree
and \(g_z(m)=0\) otherwise, where \(\omega\) counts distinct prime
divisors. Then for \(x\ge1\),
\[
 \sum_{m\le x}\frac{g_z(m)}m\ll_z (\log(2x))^z,\qquad
 \sum_{m\le x}g_z(m)\ll_z x(\log(2x))^{z-1}.
\]
\end{lemma}

\begin{proof}
It suffices to consider \(x\ge2\). For the first bound extend the sum to the product
\(\prod_{p\le x}(1+z/p)\) and apply \eqref{eq:primes}.
Squarefreeness gives
\(\sum_{m\le x}g_z(m)\log m
 \le z\sum_{v\le x}g_z(v)\vartheta(x/v)\).
Apply the first bound and divide by \(\tfrac12\log x\) for
\(\sqrt{x}<m\le x\). The remaining sum is at most
\(\sqrt{x}\sum_{m\le\sqrt{x}}g_z(m)/m\), of the required order.
\end{proof}

\section{Two factors}\label{sec:pairs}

We first record the elementary density used in both pair arguments. Put
\[
 \Delta=\prod_p(1-3p^{-2}+2p^{-3})>0.
\]
For a fixed bounded rectangle in the positive quadrant, the number of
lattice pairs \((u,v)\) in its dilation by \(X\) for which \(uv\) is
squarefree is asymptotic to \(X^2\) times its area times \(\Delta\) if
the area is positive. At each prime \(p\) the allowed residue pairs
modulo \(p^2\) have proportion
\((1-1/p)^2+2(1/p-1/p^2)(1-1/p)=1-3p^{-2}+2p^{-3}\).
Impose these conditions first for primes at most a fixed \(R\).
The Chinese remainder theorem and counting residue classes in each
interval give the finite product times the area in the limit.
In a containing box \((0,CX]^2\), failure at a prime \(p>R\) requires
\(p^2\mid u\), \(p^2\mid v\) or \(p\mid\gcd(u,v)\). These cases remove at
most \(3C^2X^2\sum_{m>R}m^{-2}\) pairs, using upper bounds for the
relevant floor counts. This proves the density, and positivity
follows from convergence of the sum of the local deficits.
The same argument with a fixed prime \(p\) excluded from both coordinates
replaces its local factor by \((1-1/p)^2\), giving density at least
\(\Delta/4\). Finite rectangular upper and lower approximations extend
the density to bounded regions with piecewise smooth boundary.

\paragraph{Cube pairs.}
We use the complementary classes of \cite{FJKPS,YZ}.
Every positive integer has a unique form \(u v^2 t^3\) with \(uv\) squarefree.
The product with a second integer is a cube exactly when the second
integer has form \(v u^2 s^3\), by reducing all exponents modulo three.
Thus the noncube classes occur in pairs indexed by \(u<v\).
Each class is joined to every member of the opposite class and to no
other noncube class. The minimum number of deletions is the size of the
smaller class for each pair of classes, since leaving any member in each
class would leave a forbidden pair. The smaller class consists of
\(uv^2t^3\le n\). The cube class itself requires deletion of all but
one cube in the distinct case and all cubes in the repeated case.
Consequently both minima differ by \(O(n^{1/3})\) from the number of triples
\[
 uv\ \text{squarefree},\qquad 1\le u<v,\qquad uv^2 t^3\le n.
\]
Set \(X=n^{1/3}\). For fixed \(t\), the number of pairs divided by \(X^2\)
tends to \(\Delta\) times the area
\[
 \int_0^{1/t} y\,dy+\int_{1/t}^{\infty}(t^3y^2)^{-1}\,dy
 =\frac{3}{2t^2}.
\]
Indeed the region in the variables \(x=u/X,\ y=v/X\) is
\(0<x<y,\ xy^2\le t^{-3}\). For \(v>RX\) the pairs number at most
\(\sum_{v>RX}X^3/(t^3v^2)\ll X^2/(Rt^3)\), justifying removal of the
bounded-region cutoff. For \(X/t\ge1\), splitting at \(v=X/t\) and
dropping squarefreeness bounds the count by \(3(X/t)^2\), using
\(\sum_{v>T} v^{-2}\le 2/T\) for \(T\ge1\). When \(t>X\) the count is zero.
Summing the slice limits follows by the majorant \(3/t^2\) and gives
the constant in Theorem~\ref{thm:main}.

\paragraph{Pairs with \(d\ge4\).}
Set \(X=n^{1/d}\), fix a prime \(p\), and set
\(a=p^{-(d-3)/(d-2)}\) and \(b=p^{-1/(d-2)}\).
Use integers \(u\le aX/2\) and \(bX/2<v\le bX\) with \(uvp\)
squarefree. Then \(u<v\) since \(a\le b\). The pair
\[
 \bigl(uv^{d-1}p^2,\;vu^{d-1}p^{d-2}\bigr)
\]
has product \((uvp)^d\) and both entries are at most \(n\), since
\(ab^{d-1}p^2=ba^{d-1}p^{d-2}=1\). The exponents \(1,d-1\) recover
the two coordinates \(u,v\) from either entry, in opposite orders.
This separates the two sides by the inequality \(u<v\), including when
\(d-2=2\). The middle exponent recovers \(p\), so all these pairs are
disjoint across triples \((u,v,p)\). For each fixed \(p\), the rectangle
density just proved gives a limit for the number of such pairs divided
by \(X^2\) of at least \(\Delta ab/16=\Delta/(16p)\).
Hence the lower limit of \(\Ddis(2,d;n)/X^2\) is at least
\((\Delta/16)\sum_{p\in S}1/p\) for every fixed finite set \(S\) of primes.
The sum in \eqref{eq:primes} diverges, proving the claimed divergence
for both conventions.

\section{The entropy threshold}\label{sec:threshold}

For a finite probability law \(P\) let
\(\Ent(P)=-\sum_x P(x)\log P(x)\), with zero terms omitted.
The maximum of \(\Ent\) on the alphabet \(0,\ldots,q\) with mean
\(r=q/k\) equals \(\log A(k,q)\).
For \(y>0\) put \(Z(y)=\sum_{j=0}^q y^j\) and \(p_j=y^j/Z(y)\).
The mean of this law is strictly increasing in \(\log y\), since its
derivative is the positive variance. Its range is \((0,q/2]\) on
\(0<y\le1\), so there is a unique \(y\) with mean \(r\).
The derivative of \(\log(y^{-r}Z(y))\) vanishes there, also at the
endpoint when \(k=2\). This gives the minimum. For any law \(P\)
of the same mean, \(\Ent(P)\le-\sum_j P(j)\log p_j=\Ent(p)\)
by nonnegative relative entropy, which follows from \(\log x\le x-1\).

For \(k=2\) the minimiser is 1, giving \(A(2,q)=q+1\). Now assume \(k\ge3\).
At a fixed \(q\), the maximum entropy is increasing in the mean below
\(q/2\), by the minimum formula with \(y\le1\). Enlarging the support at
fixed mean can only increase the maximum. At fixed \(k\), increasing
\(q\) by one strictly increases the maximum. Indeed adding an independent
Bernoulli variable of mean \(1/k\) produces a mixture of the optimising
law and its translate by one. Strict concavity yields an entropy
increase. These facts give the following sign bounds:
\begin{align}
 A(k,1)&<2, \label{eq:q1}\\
 A(k,q)&>2 &&(q\ge2,\ k\le3q),\label{eq:signlo}\\
 A(k,q)&<2 &&(k\ge 3.41q).\label{eq:signhi}
\end{align}
For \eqref{eq:q1} the mean is below \(1/2\) on two points.
For \eqref{eq:signlo}, compare with mean \(1/3\) on \(\{0,1,2\}\).
The law \((13,4,1)/18\) has this mean and entropy above \(\log2\)
because \(18^{18}>2^{18}13^{13}4^4\).
For \eqref{eq:signhi}, test \(y=100/441\) and replace \(Z(y)\) by the
infinite geometric sum. The required inequality is
\(441^{441}<2^{341}100^{100}341^{341}\).

Suppose \(q\ge2,\ k>3q\) and \(A(k,q)=2\). At \(y=1/3\) the mean on
\(\{0,1,2\}\) is \(5/13>q/k\). The mean with larger support at the same
\(y\) can only increase, so the minimiser satisfies \(y<1/3\).
The equation \(Z(y)^k=2^k y^q\) makes \(y\) a root of a monic integer
polynomial with constant term 1, so \(y\) is an algebraic integer and a
unit. Its degree is at most \(q\) by the mean equation
\(\sum_{j=0}^q(kj-q)y^j=0\). Multiplying this equation by \(1-y\)
gives, for every conjugate \(z\),
\[
 q(k-1)z^{q+1}=k\sum_{j=1}^q z^j-q .
\]
If \(|z|\ge1\), division of absolute values by \(|z|^q\) yields
\(|z|\le(k+1)/(k-1)\), a bound also valid if \(|z|<1\).
The absolute norm of \(y\) is then less than
\(\exp(2q/(k-1))/3\le e^{2/3}/3<1\). This contradicts the unit norm.
Thus equality is possible only for \(k=2,q=1\). The strict sign for any
other pair can be decided by rational bisection of the mean equation
and interval testing of \(Z(y)^k-2^ky^q\).

\section{A deletion set below the threshold}\label{sec:upper}

Assume \(k\ge3,\ A(k,q)<2\), so \(q<k\) by \eqref{eq:signlo}
and \eqref{eq:q1}. Write \(X=n^{1/d}\) and \(L=\log\log X\).
We bound \(\Drep(k,d;n)\) by constructing a set that meets every
forbidden ordered tuple, repetitions included. The bound is
\begin{equation}\label{eq:upper}
 \Drep(k,d;n)\ll X^k(\log X)^{A(k,q)-2}L^{O(1)}.
\end{equation}

If \(\prod_i a_i=x^d\), then \(x\le X^k\). Write \(x=Fu\) where \(F\)
is the product of its prime powers of exponent at least two and
\(u\) is squarefree, with \(\gcd(F,u)=1\). Put
\(T=\binom{d+k-1}{k-1}\). There are
\(\tau_k(F^d)\,T^{\omega(u)}\) ordered positive factorisations of \(x^d\)
into \(k\) factors, where \(\tau_k\) counts ordered factorisations.
Take \(J>4(T+3)\). The number of tuples with \(F>(\log X)^J\) is
\[
 \ll X^k(\log X)^T
       \sum_{F>(\log X)^J}\frac{\tau_k(F^d)}{F}
 \ll X^k(\log X)^{-3}.
\]
For the first bound apply Lemma~\ref{lem:moment} with \(z=T\) to the
possible \(u\). The sum is over \(F\) whose prime exponents are all at
least two. The series \(\sum_F\tau_k(F^d)F^{-3/4}\) converges by its
Euler product. Its factors are \(1+O_{k,d}(p^{-3/2})\), since
\(\tau_k(p^{dm})=\binom{dm+k-1}{k-1}\) grows polynomially in \(m\).
Deleting one entry from each such tuple costs at most their count.

For the other tuples write \(a_i=c_i b_i\), with \(c_i\mid F^d\)
and \(b_i\mid u^d\). Let \(\rad(a)\) be the product of the distinct
primes dividing \(a\). Choose a constant
\(C>Jd+d+4\), and put \(Y=X^k/(\log X)^C\).
Delete every entry \(a_i\) of these tuples with \(\rad(a_i)<Y\).
There are at most \((\log X)^{Jd}\) possible integers \(c_i\).
For each, the number of \(b_i\) of radical at most \(Y\) is at most
\(\sum_{m\le Y}g_d(m)\), by choosing an exponent from 1 to \(d\)
for each prime of a squarefree radical \(m\).
Lemma~\ref{lem:moment} gives a cost \(O(X^k(\log X)^{-3})\).

In any surviving tuple, a prime of exponent \(v\) in \(x\) that appears
in \(\ell\) entries contributes \(p^{kv-\ell}\) to the integer
\[
 E=\frac{x^k}{\prod_i\rad(a_i)}\le(\log X)^{kC}.
\]
Let \(D\) be the product of full prime powers in \(x\) for primes with
\(v>1\) or \(\ell<k\). Then \(D\mid E\), since \(kv-\ell\ge v\)
for these primes. Each other prime occurs at all positions with
exponent \(1+t_i\) and \(\sum_i t_i=q\).
In row \(i\) write \(a_i=h_i\prod_{t=0}^q b_{it}^{\,1+t}\), where
\(h_i\mid D^d\) and \(b_{it}\) is the squarefree product of these
remaining primes with exponent \(1+t\) at that row.
Then \(\prod_t b_{it}=x/D\). Since \(\rad(a_i)\mid x\) and all
remaining radicals are at least \(Y\), we have \(x\ge Y\) and
\(a_i\ge x^d/(X^d)^{k-1}\ge X^d/(\log X)^{Cd}\).
It follows that
\begin{align}
 \sum_t\log b_{it}&=k\log X+O(L), \label{eq:sumlogs}\\
 \sum_t t\log b_{it}&=q\log X+O(L). \label{eq:weightedlogs}
\end{align}
Subtracting \eqref{eq:weightedlogs} from \eqref{eq:sumlogs} shows
\(\log b_{i0}\gg\log X\) because \(q<k\).
Equation~\eqref{eq:weightedlogs} shows \(\log b_{ij}\gg\log X\)
for at least one \(j>0\).

Take the minimising \(y\) in the threshold and set \(z_t=y^{t-q/k}\).
Each remaining prime contributes weight \(z_{t_i}\) to row \(i\).
Thus \(W_i=\prod_t z_t^{\omega(b_{it})}\) satisfies \(\prod_i W_i=1\),
and some row has \(W_i\ge1\).
Delete all integers admitting a representation satisfying the preceding
constraints with \(W_i\ge1\). We may bound their number by a sum of
weights. For fixed \(D,h_i,j\) use dyadic bins \(b_{it}\in[U_t,2U_t)\).
After choosing the bins other than \(0,j\), the two log constraints
give \(O(L^2)\) choices of the pair of bins for \(0,j\), since their
coefficient matrix has determinant \(j\). In any admissible box
\(\prod_t U_t\le X^k/D\) and \(\log(2U_0),\log(2U_j)\asymp\log X\).
Lemma~\ref{lem:moment}, ignoring coprimality between the \(b_{it}\),
bounds the box weight by
\[
 \ll \frac{X^k}{D}(\log X)^{z_0+z_j-2}
     \prod_{t\ne0,j}(\log(2U_t))^{z_t-1}.
\]
The sum over bins for each remaining \(t\) is \(O((\log X)^{z_t})\)
since \(z_t>0\). Sum over \(j\), \(h_i\mid D^d\), and \(D\le(\log X)^{kC}\).
The last two sums cost at most
\(\sum_{D\le(\log X)^{kC}}\tau(D^d)/D\ll L^{d+1}\), where
the Euler factors are \(1+(d+1)/p+O_d(p^{-2})\) and \eqref{eq:primes}
applies. Since \(\sum_t z_t=A(k,q)\), this proves \eqref{eq:upper}
including the earlier exceptional deletions. The right side is
\(o(X^k)\).

\section{A matching bound for prime patterns}\label{sec:matching}

A \emph{pattern} is a vector \(c=(c_1,\ldots,c_k)\) of nonnegative
integers with sum \(q\). A prime of pattern \(c\) has exponent \(1+c_i\)
in row \(i\), hence total exponent \(d\) in the product.
Denote by \(H(\lambda)=\sum_c\lambda_c(1-\log\lambda_c)\) the
modified entropy of a finite positive mass vector. For the marginal
\(\lambda^{(i)}_a=\sum_{c:c_i=a}\lambda_c\) we use the same formula,
omitting zero masses.

\begin{proposition}\label{prop:match}
Let \(k\ge3\), and let \(\lambda_c>0\) be masses on a nonempty set
\(\mathcal C\) of patterns, with the set and masses invariant under
permutations of the coordinates. Put
\(\beta=\min\{H(\lambda)-k,H(\lambda^{(1)})-2\}\).
For some \(C>0\) and all sufficiently large \(n\),
\[
 \Ddis(k,d;n)\gg n^{k/d}(\log n)^\beta(\log\log n)^{-C}.
\]
\end{proposition}

\begin{proof}
We will construct many tuples and bound the number through any one
integer. The two terms defining \(\beta\) account for the number of
tuples available and the loss from overlaps.

The argument is closely related to the entropy method of Ford, Green
and Koukoulopoulos~\cite{FGK}. Compare Definition~3.3 for entropy on
cosets, the proof of (5.24) for the cost of independent constraints,
and (8.7) and the proof of (8.4) for submodularity and symmetry
(numbering in the arXiv version). Here the patterns are exponent
vectors with fixed coordinate sum. We keep one row fixed and count
reassignments that preserve the pattern counts and change each row
product by at most a bounded factor.

\textbf{Entropy of grouped patterns.}
Fix \(i\), and put \(W=\{v\in\mathbb R^k:v_i=\sum_j v_j=0\}\).
For a subspace \(V\subseteq W\), group patterns into their cosets
modulo \(V\) and let \(\lambda_V\) denote the vector of the class masses.
We first show that
\begin{equation}\label{eq:rho}
 \max_{V\subseteq W}\{H(\lambda)-H(\lambda_V)-\dim V\}
 =\max\{0,H(\lambda)-H(\lambda^{(i)})-(k-2)\}=:\rho.
\end{equation}
Let \(T=\sum_c\lambda_c\), and consider a random pattern with law
\(\lambda/T\). Write \(X_V\) for its class modulo \(V\).
Then \(H(\lambda_V)=T(1-\log T)+T\Ent(X_V)\).
The pair of classes \((X_U,X_V)\) identifies \(X_{U\cap V}\) and
both classes determine \(X_{U+V}\). Conditioning on that common class
and using subadditivity of conditional entropy yields
\[
 H(\lambda_U)+H(\lambda_V)
 \ \ge\ H(\lambda_{U\cap V})+H(\lambda_{U+V}).
\]
Here subadditivity follows by applying nonnegative relative entropy
to a joint law and the product of its marginals within each class.
Dimension satisfies equality in the same relation. Thus minimisers of
\(H(\lambda_V)+\dim V\) are closed under taking sums. A minimiser exists
since the partition and dimension have finitely many possibilities.
A minimiser of largest dimension contains all others and so is invariant
under permutations fixing \(i\). If an invariant subspace of \(W\)
contains a nonzero vector, that vector has two unequal coordinates
away from \(i\). Subtracting the transposed vector produces a nonzero
multiple of a difference of coordinate vectors. The orbit of that
difference spans \(W\), so the invariant subspace is \(W\).
The largest minimiser is therefore \(0\) or \(W\).
On \(\mathcal C\), a coset modulo \(W\) is determined exactly by \(c_i\),
which proves \eqref{eq:rho}. The value is the same for all rows.

\medskip\noindent\textbf{Samples of small primes.}
Set \(X=n^{1/d}\), \(L=\log\log X\), and let \(\ell_c=\lfloor\lambda_c L\rfloor\).
For each \(c\) take \(\ell_c\) labelled slots of pattern \(c\).
In each slot independently sample a prime from
\[
 L^{2|\mathcal C|+6}< p\le\exp((\log X)/L^2)
\]
with probability \(1/(\mu p)\), where \(\mu\) is the sum of \(1/p\) on
this range. Equation~\eqref{eq:primes} gives \(\mu=L+O(\log L)\).
Give \(p\) the bin \(\lfloor\log\log p\rfloor\).
A sample is good if its primes are distinct and, for every \(c\) and
\(0\le h\le\lfloor L\rfloor\), at most \(\lambda_ch+C_0\log L\) of
the slots of pattern \(c\) have bin at most \(h\).
Here \(C_0\) is a sufficiently large fixed constant.

The probability of a good sample is \(\gg L^{-|\mathcal C|}\).
To see this, use independent uniform points of \([0,1]\) and the
increasing quantile map to sample the primes. For one pattern divide
\([0,1]\) into \(\ell_c\) equal intervals. Their occupancies are
invariant in law under cyclic rotation. For any recorded occupancies,
subtract 1 from each of them and start after a largest partial sum.
Since the adjusted total is zero, in that cyclic rotation the sum of
any initial segment of adjusted occupancies is nonpositive.
Thus with probability at least \(1/\ell_c\), the number of points at
most \(u\) is at most \(\lceil\ell_c u\rceil\) simultaneously for all
\(u\in[0,1]\), ignoring boundary events of probability zero.
The sampling probability of bins at most \(h\) is at most
\((h+O(1))/\mu\) by \eqref{eq:primes}, giving the required bound for
each pattern. Independence gives joint probability
\(\gg L^{-|\mathcal C|}\). The probability of any equal pair of primes
is at most
\(O(L^2\mu^{-2}\sum_{m>L^{2|\mathcal C|+6}}m^{-2})\),
which can be subtracted without changing the order.

\medskip\noindent\textbf{How many assignments can agree at a row?}
Let \(Z_i\) count assignments of patterns \(b\in\mathcal C\) to slots of
pattern \(c\), allowing \(b=c\). Require \(b_i=c_i\), unchanged pattern
counts and
\begin{equation}\label{eq:logmeet}
 \left\|\,\sum_{\mathrm{slots}}(b-c)\log p\,\right\|_\infty\le d\log B ,
\end{equation}
where \(B\) is the constant from Section~\ref{sec:primes}.
We claim that
\begin{equation}\label{eq:zbound}
 \mathbb E[\mathbf1_{\mathrm{good}}Z_i]\ll e^{\rho L}L^{O(1)}.
\end{equation}

For each assignment, process its nonzero displacements \(b-c\) in
decreasing order of bin, breaking ties by slot labels. Retain a
displacement when it is outside the span of those retained so far.
Record the retained slot labels, destinations and bins. All displacement
vectors lie in \(W\), so at most \(k-2\) slots are retained in any record.
There are \(L^{O(1)}\) possible records, since there are \(O(L)\) slots
and \(O(L)\) bins. Fix a possible record and write \(V_h\) for the span of its
retained vectors of bin at least \(h\). An unretained slot of bin \(h\)
can move only inside its class modulo \(V_h\).

Condition only on the unrecorded primes. We have yet to impose the
record, so the recorded primes remain independent. Give each move
weight \(\lambda_b/\lambda_c\). Count-preserving assignments have
product weight 1, so summing product weights over all assignments
gives an upper bound. Recorded slots have fixed weights with
product \(O(1)\). At each unrecorded slot of bin \(h\) and pattern \(c\),
the sum of weights over allowed destinations is bounded by
\(\lambda_{V_h}(c+V_h)/\lambda_c\), with numerator the class mass.
Write \(g_c(h)\) for the logarithm of this ratio. It is nonnegative
and nonincreasing in \(h\), and vanishes for \(h>\lfloor L\rfloor\).
The prefix bounds of a good sample also hold among unrecorded slots.
If they fail there are no good completions. Otherwise summing by parts,
the logarithm of the product of the bounds on the unrecorded slots is
at most
\begin{align*}
 \sum_{c,h}(\lambda_c h+C_0\log L)(g_c(h)-g_c(h+1))
 &\le \sum_{h\ge0}\sum_c\lambda_c g_c(h)+O(\log L)\\
 &=\sum_{h\ge0}\bigl(H(\lambda)-H(\lambda_{V_h})\bigr)+O(\log L).
\end{align*}

Once the unrecorded destinations are specified, condition
\eqref{eq:logmeet} imposes a separate interval of bounded length on the
logarithm of each recorded prime. Indeed the recorded displacement
vectors are linearly independent, so for each one take a linear
functional giving 1 on that vector and 0 on the others.
These functionals can be chosen with uniformly bounded coefficients,
as the vectors are drawn from a fixed finite set. Applying the functional
to the sum in \eqref{eq:logmeet} eliminates all other unknown terms.
If a recorded bin is \(h_e\), intersecting its constraint with that bin
gives a prime interval contained in \([Y,C_1Y]\) with
\(\log Y\ge e^{h_e}\), unless the interval is empty.
The upper estimate \(\pi(x)\ll x/\log x\) bounds its reciprocal prime
mass by \(O(e^{-h_e})\). Independence, conditional only on the
unrecorded primes, bounds the probability of the recorded prime
constraints by \(O(\exp(-\sum_e h_e))\), since \(\mu\ge1\).
The sum of the ranks \(\sum_{h\ge0}\dim V_h\) is \(\sum_e(h_e+1)\).
Combining the product weight and probability bounds for this record
therefore gives
\[
 L^{O(1)}\exp\left(
 \sum_{h=0}^{\lfloor L\rfloor}
 \{H(\lambda)-H(\lambda_{V_h})-\dim V_h\}\right)
 \ll L^{O(1)}e^{\rho L}.
\]
This bound also holds after averaging over the unrecorded primes.
Summing over the possible records proves \eqref{eq:zbound}.
By Markov's inequality and the union bound, a set of good samples of
probability \(\gg L^{-|\mathcal C|}\) has
\(Z_i\le e^{\rho L}L^{C_2}\) for every row, for some constant \(C_2\).
Keep those samples.

\medskip\noindent\textbf{Constructing the matching.}
For a kept sample let \(S_i=\prod_{\mathrm{slots}}p^{1+c_i}\).
The matrix \(J_k+qI_k\), with \(J_k\) the all-ones matrix, is invertible
since its eigenvalues are \(k+q\) and \(q\). Define positive \(Q_j\)
by
\[
 (J_k+qI_k)(\log Q_j)_{j=1}^k
      =(\log n-\log S_i)_{i=1}^k .
\]
There are \(O(L)\) slots and \(\log p\le(\log X)/L^2\) for their primes.
Hence \(\log S_i=O((\log X)/L)\) and
\(\log Q_j=\log X+O((\log X)/L)\), uniformly.
Summing the equations gives
\(\prod_j Q_j=X^k/\prod_{\mathrm{slots}}p\), since the exponent sum of each
small prime is \(d\).
Choose distinct primes \(P_j\in[Q_j/B,Q_j]\) and let
\[
 a_i=S_i\prod_{j=1}^k P_j^{\,1+q\mathbf1_{j=i}} .
\]
Every \(a_i\) lies in \([n/B^d,n]\), and their product is a \(d\)th
power. All \(P_j>\sqrt X\) and all slot primes are at most \(\sqrt X\)
for large \(n\). The distinguished exponent \(q+1\) at \(P_i\)
ensures all rows are distinct. By the prime interval bound in
Section~\ref{sec:primes}, excluding already chosen \(P_j\) as needed,
there are \(\gg X^k/((\log X)^k\prod_{\mathrm{slots}}p)\) choices.

The probability of one labelled sample is
\(\mu^{-\sum_c\ell_c}/\prod_{\mathrm{slots}}p\).
Unique factorisation recovers the patterns and the ordered large primes
from the resulting ordered tuple. Thus a tuple has at most
\(\prod_c\ell_c!\) labellings of its small primes. The number of distinct
ordered tuples is
\begin{align*}
 \gg \frac{X^k}{(\log X)^k}L^{-|\mathcal C|}
       \prod_c\frac{\mu^{\ell_c}}{\ell_c!}
 \gg X^k e^{(H(\lambda)-k)L}L^{-O(1)} .
\end{align*}
For the second bound, integral comparison in the log factorial gives
\(\log(\mu^{\ell_c}/\ell_c!)=\lambda_c(1-\log\lambda_c)L+O(\log L)\).

Fix a vertex of a constructed tuple. Every other constructed tuple
containing that vertex has the same set of large primes and the
same set of small primes, because every prime occurs in every row.
Align the rows of the tuples by their distinguished large primes.
The alignment preserves the pattern counts by symmetry. It places the
fixed vertex in the same row \(i\); the small primes still have the
same exponents there. Since both tuples have all entries in
\([n/B^d,n]\), the changes in the logarithms of the row products are
bounded in absolute value by \(d\log B\). The contributions of the
large primes are unchanged after alignment. Consequently the
reassignment of small primes is counted by \(Z_i\) for the fixed
sample. Each reassignment determines the aligned tuple, so the
number of ordered tuples through the vertex is at most
\(k!e^{\rho L}L^{C_2}\). Greedily selecting pairwise disjoint tuples
removes at most \(k\cdot k!e^{\rho L}L^{C_2}\) tuples per selection,
including the one selected. Each selected tuple requires a separate
deletion. Since \(H(\lambda)-k-\rho=\beta\) and
\(e^L=\log X=(\log n)/d\), the proposition follows.
\end{proof}

\section{Choosing the masses above the threshold}\label{sec:witness}

Let \(k\ge3\) and \(A(k,q)>2\). We require a symmetric law \(P\) on
the patterns of sum \(q\) such that
\begin{equation}\label{eq:wit}
 \Ent(P)>k/2-1+\log2,\qquad \Ent(P_i)>\log2\quad(1\le i\le k).
\end{equation}
Then \(\lambda_c=2P(c)\) on the support gives both positive terms in
the minimum defining \(\beta\) in Proposition~\ref{prop:match}.
Indeed \(H(2P)=2(1-\log 2+\Ent(P))\), and likewise for the marginals.
The proposition proves divergence, since
\((\log n)^\beta(\log\log n)^{-C}\to\infty\) for \(\beta>0\).

For a fixed \(k\) first take the smallest \(q\) for which \(A(k,q)>2\).
Such a \(q\) exists by \eqref{eq:signlo}. The bounds
\eqref{eq:q1}--\eqref{eq:signhi} give \(q\ge2\), \(k<3.41q\), and
\(k>3(q-1)\) if \(q\ge3\). In particular \(q<k\). If \(q\ge6\),
we also have \(k>(17/5)(q-1)\): otherwise the mean at \(q-1\)
is at least \(5/17\) and its maximum entropy is at least
\(\log A(17,5)>\log2\). The comparison \(A(17,5)>2\) is checked in
Appendix~\ref{app:certificate}.

Let \(p_j=y^j/Z(y)\) be the maximising law at mean \(q/k\).
For each \(j=2,\ldots,q\), write \(q=jv_j+r_j\), with \(0\le r_j<j\).
Assign probability \(w_j=kp_j/v_j\) uniformly to the orbit of the
pattern with \(v_j\) coordinates equal to \(j\), \(r_j\) ones, and
zeros elsewhere. Put the remaining probability
\(w_1=1-\sum_{j\ge2}w_j\) uniformly on the orbit of the pattern with
\(q\) ones. Every listed pattern fits in \(k\) coordinates since \(q<k\).
The estimates below give \(w_1>0\). The marginal agrees with \(p_j\)
for \(j\ge2\) by construction, and agreement for 0 and 1 follows
from the mean and total probability. This proves the marginal
entropy condition in \eqref{eq:wit}. The disjoint orbits have sizes
\[
 M_1=\binom{k}{q},\qquad M_j=\binom{k}{v_j}\binom{k-v_j}{r_j}
       \quad (2\le j\le q).
\]
Thus \(\Ent(P)=\sum_{j=1}^q w_j\log(M_j/w_j)\).
For \(2\le q<400\), the exact rational bounds in
Appendix~\ref{app:certificate} verify \(w_1>0\) and the joint
entropy condition on every pair in the indicated ranges.

For \(q\ge400\) we have \(3.39<k/q<3.41\).
The infinite geometric law with parameter \(0.226\) has mean below
\(100/341\). The law with parameter \(0.228\) truncated to
\(0,\ldots,7\) has mean above \(100/339\), as in
Appendix~\ref{app:certificate}. Comparison of means gives
\(0.226<y<0.228\), and hence \(p_j\le0.775(0.228)^j\) by the
bound on its normalising factor in the appendix.
Put \(x=100/341\), \(u_j=x(1/j-1/400)\) for \(2\le j\le8\), and
write \(h(t)=-t\log t-(1-t)\log(1-t)\).
Since \(q/k>x\) and \(q\ge400\), we have \(v_j/k\ge u_j\).
Therefore
\[
 w_j\le b_j=\frac{0.775(0.228)^j}{u_j}\ (2\le j\le8),\qquad
 \sum_{j\ge9}w_j\le b_*=
       2(3.41)(0.775)\sum_{j\ge9}j(0.228)^j .
\]
The last bound uses \(\lfloor q/j\rfloor\ge q/(2j)\) for \(j\le q\).
The appendix gives \(b_*+\sum_{j=2}^8 b_j<0.412\), so \(w_1>0\).
For \(0<v<k\),
\(\log\binom{k}{v}\ge k h(v/k)-\log(k+1)\).
Indeed, in the binomial distribution with parameter \(v/k\),
the term at \(v\) is maximal by the ratios of consecutive terms
and hence at least \(1/(k+1)\).
All proportions \(v_j/k\) and \(q/k\) are below \(1/2\), where \(h\)
is increasing. Dropping the nonnegative mixing entropy of the orbits
and using \(h(u_j)\le h(x)\) yields
\[
 \frac{\Ent(P)}k\ge
     \left(1-b_*-\sum_{j=2}^8 b_j\right)h(x)
     +\sum_{j=2}^8 b_jh(u_j)-\frac{\log(k+1)}k.
\]
The first terms exceed \(0.510\) by the appendix, and the subtracted
term is below \(0.006\) since \(k\ge1356\) and
\(\log(k+1)/k\) decreases. Thus \(\Ent(P)>k/2\), as needed.

For any larger \(q'\) with the same \(k\), add \(q'-q\) to a uniformly
random coordinate chosen independently of the pattern. The resulting
law is symmetric and is a mixture of translates of \(P\).
Concavity of entropy gives a joint entropy at least \(\Ent(P)\),
and likewise for each marginal, which is a mixture of a marginal
and a translate. This proves \eqref{eq:wit} for every \(q\) above the
threshold. Proposition~\ref{prop:match}, the upper bound
\eqref{eq:upper}, and the proof for pairs now give
Theorem~\ref{thm:main}, all using \(X=n^{1/d}\) at arbitrary
integer cutoffs \(n\).

\section*{Provenance and verification}

Baris Ari directed this work through BarisLabs, his personal research
and open-source initiative exploring how AI agents can be guided,
coordinated and independently checked while contributing to scientific
and open-source communities. OpenAI Codex agents searched
the literature, developed the mathematical arguments, wrote the
Lean formalisation and drafted the explanatory material and this
manuscript. GPT-6.2 Sol agents worked on proof development and
verification. Separate GPT-6.3 Astra agents independently reviewed
earlier written arguments and the formal statements and proofs.
The formal checks used pinned Lean and Mathlib versions. A separate
Astra agent also reviewed this manuscript and checked the rational
bounds in Appendix~\ref{app:certificate}.

The exact formal statements are in \texttt{Problem34/Complete.lean}
in the BarisLabs v1.1.0 release \cite{BL2}. The formal lower-bound
proof uses fixed blocks of labelled primes and a second-moment
count of overlaps. The proof in Section~\ref{sec:matching} uses
weighted assignments and a matching. The Lean release verifies the limit
classification. For cube pairs it expresses the density in the limit
as a limit of finite residue counts, evaluated here as \(\Delta\)
in Section~\ref{sec:pairs}. The written matching argument and the
rational checks in the appendix are supplied for direct inspection.

\appendix
\section{Rational arithmetic for the entropy comparisons}\label{app:certificate}

We record the finite checks with rational inputs and recurrences.
All finite decimals below denote exact rationals.
For \(1\le s\le2\) define
\[
 S(s)=2\sum_{a=0}^{10}\frac{((s-1)/(s+1))^{2a+1}}{2a+1}.
\]
Integrating the geometric series for \((1-z^2)^{-1}\) gives the
series for \(\log s\) with all terms nonnegative on this interval.
The omitted tail is at most \(2(1/3)^{23}/(23(1-1/9))<10^{-11}\).
In particular \(\log 2<S(2)+10^{-11}<0.694\).
For \(v\ge1\) let \(e\) satisfy \(2^e\le v<2^{e+1}\), put \(U=10^{12}\),
and define the rational lower log function
\begin{equation}\label{eq:lowerlog}
 \ell(v)=\frac{\big\lfloor U\{eS(2)+S(\lfloor U v/2^e\rfloor/U)\}\big\rfloor}{U}
 \ \le\ \log v .
\end{equation}
Both roundings are downward. Put \(h_-(t)=t\ell(1/t)+(1-t)\ell(1/(1-t))\).

\paragraph{Bisection.}
Put \(b=2^{22}\). For \(k\ge3\) use integer endpoints \(l_0=0\),
\(u_0=b\) to bracket the numerator of the root with denominator \(b\).
At each step with \(u-l>1\) set \(a=\lfloor(l+u)/2\rfloor\). If
\[
 (ka-q(b-a))\,b^{q+1}+
 (q(b-a)-k((q+1)b-qa))\,a^{q+1}<0 ,
\]
replace \(l\) by \(a\). Otherwise replace \(u\) by \(a\).
This expression is the mean polynomial
\(\sum_{t=0}^q(kt-q)(a/b)^t\) multiplied by
\((1-a/b)^2 b^{q+2}\), so its sign agrees at interior points.
Stop with \(L_0=l/b\) and \(U_0=u/b\), which bracket \(y\).
For \(k=17,q=5\) the check is
\((\sum_{t=0}^5 L_0^t)^{17}>2^{17}U_0^5\).

\paragraph{Finite ranges.}
Use \(q=2,\ldots,399\). For each \(q\) check \(k\) from the lower endpoint
below up to \(\lfloor 341q/100\rfloor\), inclusive:
\[
 3\ (q=2),\qquad 3(q-1)+1\ (3\le q\le5),\qquad
 \lfloor17(q-1)/5\rfloor+1\ (6\le q\le399).
\]
Set \(m=\min(q,12)\) and \(R=(1-U_0^{m+1})^{-1}\).
For \(j=2,\ldots,m\) form lower and upper bounds for \(w_j\):
\[
 d_j=\frac{k L_0^j(1-U_0)}{v_j}
       \begin{cases}(1-L_0^{q+1})^{-1}&q\le12,\\1&q>12,\end{cases}
 \qquad
 e_j=\frac{k U_0^j(1-L_0)R}{v_j}.
\]
These follow from \(p_j=y^j(1-y)/(1-y^{q+1})\).
For \(q>12\), the mass beyond \(m\) is at most
\(T_*=kU_0^{m+1}R/(1-U_0)\), by \(v_j\ge1\) and the geometric sum.
Use \(T_*=0\) otherwise, and set
\[
 d_1=1-T_*-\sum_{j=2}^m e_j,\qquad
 e_1=1-\sum_{j=2}^m d_j .
\]
The checks give \(0<L_0<U_0<1\), \(0<d_j\le e_j<1\)
for \(2\le j\le m\), \(0<d_1\le e_1\le1\), and
\begin{equation}\label{eq:finitecheck}
 \sum_{j=1}^m d_j\,\ell(M_j/e_j)-k/2+1-0.694>0
\end{equation}
in all 2,116 cases. The minimum of the rational expression on the left
is attained at \(k=40,q=12\) and is greater than \(257/1000\).
For reproduction these bounds require only iterating the given
\((q,k)\) ranges, performing bisection and applying
\eqref{eq:lowerlog} to each \(M_j/e_j\).
Since \(d_j\le w_j\le e_j\), each term \(w_j\log(M_j/w_j)\)
is bounded below by \(d_j\ell(M_j/e_j)\), and the terms omitted
from \eqref{eq:finitecheck} are nonnegative. This verifies the
requisite entropy bound.

\paragraph{The large-\(q\) constants.}
The mean and normalisation comparisons in Section~\ref{sec:witness} use
\[
 \frac{0.226}{1-0.226}<\frac{100}{341},\qquad
 \sum_{j=0}^7(339j-100)(0.228)^j>0,\qquad
 \frac{1-0.226}{1-(0.228)^8}<0.775.
\]
With \(z=0.228\), compute the tail in \(b_*\) as
\(\sum_{j\ge9}jz^j=z^9(9-8z)/(1-z)^2\).
Using the rational \(b_j,b_*,u_j,x\) from Section~\ref{sec:witness}
and \eqref{eq:lowerlog}, direct substitution gives
\[
 b_*+\sum_{j=2}^8 b_j<0.412,\qquad
 \left(1-b_*-\sum_{j=2}^8 b_j\right)h_-(x)
       +\sum_{j=2}^8 b_jh_-(u_j)>0.510 .
\]
Finally \(\log(1357)/1356 < 11(0.694)/1356 <0.006\),
which suffices for the binomial estimate.

\end{document}